\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\newtheorem{theorem}{Theorem}
\newenvironment{proof}{\par\smallskip\noindent\textit{Proof.} }{\hfill$\square$\par\smallskip}

\title{Coverage and isolation of Chen pairs at multiples of a modulus}
\author{Hugejile Liang}\date{}
\begin{document}\maketitle
\begin{abstract}
For odd moduli $M$ between $X$ and $2X$ we count odd positive integers $k$ for which $6kM-1$ is prime and its neighbour at distance two has at most two prime factors, subject to a least-factor cutoff. Using a theorem of Lewulis, we determine the orders of magnitude of all fixed moments up to polylogarithmic ranges and obtain a transition at the square of the logarithm. For $K$ equal to the integer part of a sufficiently small constant multiple of this scale, a positive proportion of moduli have exactly one index $1\le k\le K$ for which both neighbours avoid prime factors through $X^{1/8}$, counting even indices as well. This index is odd, lies in the upper half of the range and meets the Chen condition. The right neighbour may be composite.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} 11N36, 11N13.\par
\noindent\textit{Keywords.} Chen primes, moduli, moments, rough numbers.\par
\noindent\textit{Short title.} Isolation of Chen pairs.\par}
\section{An exact distance condition}
Put $A(n)=6n-1$, $B(n)=6n+1$. At the zero residue of a ring of size $M$ the two positive indices are $x_A=kM$ and $x_B=lM$. Hence $|x_A-x_B|<M$ holds exactly when $k=l$. If such a prime pair exists for unbounded $M$ then there are infinitely many twin primes. Conversely every twin pair above $(3,5)$ can be written $6n\pm1$, so taking $M=n$ proves the converse. This equivalence allows arbitrary moduli. Restricting both $M,k$ to be odd below is an additional restriction.

Let $X$ be a sufficiently large integer, $L=\log X$, and $\mathcal M=\{X<M\le2X:M\text{ odd}\}$. For a positive integer $K$ consider $1\le k\le K$. Call a turn rough when both $6kM\pm1$ have least prime factor greater than $X^{1/8}$. Call it a Chen turn when in addition $6kM-1$ is prime and $6kM+1$ has at most two prime factors counted with multiplicity. Write $R_M$ for the number of rough turns and $C_M$ for the number of \emph{odd} Chen turns. In particular $R_M$ also counts even turns.
\begin{theorem}\label{first}
Fix $B_0\ge2$. Uniformly for $1\le K\le L^{B_0}$, put $\mu=K/L^2$. For each fixed integer $j\ge1$,
\[
 \sum_{M\in\mathcal M} C_M^j\asymp_{j,B_0} X(\mu+\mu^j),\qquad
 \#\{M\in\mathcal M:C_M>0\}\asymp_{B_0} X\min(\mu,1).
\]
There exists a sufficiently small fixed $c>0$ such that for $K=\lfloor cL^2\rfloor$ at least $\gg X$ moduli in $\mathcal M$ have $R_M=C_M=1$, with this sole rough turn in $(K/2,K]$. With $K=o(L^2)$ even the number of moduli with a rough turn is $o(X)$.
\end{theorem}
\begin{proof}
For each odd $k$ put $x=12kX$, $q=12k$ and $a=6k-1$. Both $a$ and $a+2$ are coprime to $q$. Apply \cite[Theorem 1.3]{L} with a fixed exponent $B_0+2$ in the modulus range. It counts $x/2\le n\le x-2$, $n\equiv a\pmod q$, with weight $\Lambda(n)$ and with $n+2$ having at most two factors and none below $x^{1/8}$. The weighted lower bound is $\gg x/(\varphi_2(q)\log x)$, where $\varphi_2(q)$ counts the classes $b$ with $(b(b+2),q)=1$. Higher prime powers contribute at most $O(\sqrt x\log^2 x)$, uniformly negligible. Divide by $\log x$ and use $\varphi_2(q)\le q$. The remaining primes $p=n$ satisfy $(p+1)/(6k)\equiv1\pmod2$ and $x^{1/8}>X^{1/8}$. They give odd $M=(p+1)/(6k)$ in our interval, so at least $\gg X/L^2$ moduli have this Chen turn. This also gives $\gg XK/L^2$ incidences for odd $k\in(K/2,K]$ when $K$ is large.

The first moment uses only this progression result. To isolate an odd Chen turn we must also bound coincidences with arbitrary rough turns, including even ones. For any fixed $b\ge1$ and distinct $k_1,\ldots,k_b\le K$ define
\[
 D=6\prod_i k_i\prod_{i<j}|k_i-k_j|(k_i+k_j),\qquad F(n)=\prod_{p\mid n}(1+4b/p).
\]
All $2b$ forbidden residues $\pm(6k_i)^{-1}$ are distinct at primes $p\nmid D$. Sieve all integer $M$ in the interval, retaining only primes $p>4b$, $p\nmid D$ up to $X^{1/8}$. The fixed-dimensional upper-bound sieve gives
\begin{equation}\label{upper}
 \#\{M:\text{all these turns rough}\}\ll_b XL^{-2b}F(D).
\end{equation}
For detail, use the upper beta sieve as in \cite{FI} with level $X^{1/3}$ and cut-off $X^{\eta_b}$, where $0<\eta_b<1/8$ is sufficiently small for dimension $2b$. The local density is $2b/p$ on retained primes and the product condition follows from Mertens. For squarefree $d$ supported there the remainder is $O((2b)^{\omega(d)})$ by the Chinese remainder theorem, with $\omega$ counting distinct prime factors. The summed error is $X^{1/3+o(1)}$. Omitting primes dividing $D$ costs at most the factor $F(D)$ since $(1-2b/p)^{-1}\le1+4b/p$ at $p>4b$.

The sum of $F(D)$ over the distinct ordered tuples is $O_b(K^b)$. Indeed bound it by a constant times the product of $F$ on each displayed linear factor. For fixed $m$ one has $\sum_{n\le2K}F(n)^m\ll_{m,b}K$ by expansion and the convergent product $\prod_p(1+((1+4b/p)^m-1)/p)$. Each nonzero absolute linear factor takes a given value at most $2K^{b-1}$ times. H\"older with exponent the number of factors proves the assertion. Grouping repeated indices now yields $\sum R_M^j\ll_j X\sum_{b=1}^j\mu^b$. For $C_M$ use $C_M^j\ge C_M$ for the linear lower term, and Jensen for the term of degree $j$. Cauchy--Schwarz gives the covering lower bound and the first moment the upper bound.

Finally the sum of $R_M(R_M-1)$ is $O(X\mu^2)$ by the distinct-pair estimate. This dominates the total number of odd Chen incidences on moduli with $R_M\ge2$. If $I_M$ counts odd Chen turns in the upper half, the number of isolated hits there is at least
\[
 \sum_M I_M-\sum_M R_M(R_M-1)\ge c_1X\mu-c_2X\mu^2.
\]
Fix $0<c<c_1/(2c_2)$ before letting $X$ grow. This proves the isolation claim.
\end{proof}
We use the weighted statement and numbering of version 4 in \cite{L}. The constants are not asserted to be numerically effective. Neither the choice of $c$ nor the asymptotic isolation assertion is inferred from a finite computation.
\section{What isolation counts}
The first moment counts incidences of indices and moduli. The higher moments control how often these incidences fall on the same modulus. Counting all rough indices in the collision term rules out an extra survivor even when its index is even.

For example, let $X=6000000$, $K=3$ and $M=6000109$. Since $7<X^{1/8}<8$, the first index fails at $36000655$ by five and the second at $72001307$ by seven. Trial division through the square root verifies that $108001961$ and $108001963$ are prime. Hence $R_M=C_M=1$ with $k=3$ in the upper half. For comparison, keep $X,K$ and take $M=6000081$. The first two indices fail at $36000485$ and $72000971$, divisible by five and seven respectively. At the third index $108001457$ is prime and $108001459=17\cdot6353027$ is a product of two primes. Again $R_M=C_M=1$, this time with a composite right endpoint. For $K=2$ the upper half contains no odd index. The asymptotic isolation statement uses growing $K$.

Even complete isolation does not rule out a right endpoint with two prime factors. An upper bound for composite values passing an additional test would require a separate lower bound for all passing values before it could imply a prime-pair result.
\paragraph{Contributions and use of AI.} Hugejile Liang proposed the research problems, the principal claims and the overall research design, and directed the work. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) assisted in parts of the derivations, in literature and novelty searches, in writing and checking numerical code and examples, and in drafting and revising the text. The text is a mix of human-written and AI-generated material. All arguments, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.
\paragraph{Funding.} This research received no funding.
\paragraph{Competing interests.} The author declares no competing interests.
\paragraph{Data availability.} The mathematical arguments are given in the text. Supporting computational material is supplied separately.


\begin{thebibliography}{99}
\bibitem{FI} J. Friedlander and H. Iwaniec, \emph{Opera de Cribro}, AMS Colloquium Publications 57, 2010.
\bibitem{L} P. Lewulis, Chen primes in arithmetic progressions, \emph{Acta Arith.} 182 (2018), 301--310, doi:10.4064/aa8417-1-2017. See also arXiv:1601.02873v4, Theorem 1.3.
\end{thebibliography}
\end{document}